\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm{d}}
\title{The Sharp Negative-Energy Cost of a Moving-Mirror Thermal Plateau}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com\\\small ORCID: 0009-0004-1291-515X}
\hypersetup{pdfauthor={Lin Tao}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For a smooth, complete Dirichlet mirror in \(1+1\)-dimensional Minkowski space, we fix a bound \(R\) on the laboratory rapidity and prescribe a floor \(\hbar\kappa^2/(48\pi)\) for the outgoing right stress over a laboratory retarded-time interval of length \(L\). This is feasible exactly when \(\cosh(\kappa L/4)<e^{2R}\). In that regime the smallest possible magnitude of the negative part of the right mean flux, integrated over all retarded time, has infimum \(\hbar\kappa e^{-2R}\sinh(\kappa L/4)/(12\pi)\). The lower bound needs no assumption of thermality. The infimum is not attained, but a smooth sequence with exact rest ends approaches it and realizes the restriction of the chiral thermal derivative-field state to the prescribed interval. The optimized quantity is one-sided and unweighted; it is not signed net energy.
\end{abstract}

\section{Laboratory constraints and result}

Consider a real massless scalar to the right of a prescribed, perfectly reflecting Dirichlet mirror in flat \(1+1\) dimensions. Set the speed of light to one and retain \(\hbar\) and \(k_B\). The laboratory null coordinates are \(u=t-z\) and \(v=t+z\). The mirror follows \(v=p(u)\), where \(p:\R\to\R\) is a smooth increasing diffeomorphism. Its laboratory velocity is \((p'-1)/(p'+1)\), so the rapidity is
\[
 \eta(u)=\frac12\log p'(u).
\]
Fix \(R>0\) and impose \(|\eta(u)|\le R\) at every mirror event. Require exact rest in the distant past and future: \(p'=1\) outside a compact interval. The setup and return are finite for each trajectory but are not subject to a common duration, acceleration, or jerk bound. The incoming field on the right is in the Minkowski vacuum.

For prescribed \(L>0\) and \(\kappa>0\), define \(I=[-L/2,L/2]\) and \(F_\kappa=\hbar\kappa^2/(48\pi)\). Write \(F_R(u)\) for the renormalized outgoing \(T_{uu}\) expectation at right future null infinity. The demand is \(F_R(u)\ge F_\kappa\) on \(I\); the cost is
\begin{equation}
 E_R^-[p]=\int_{\R}[-F_R(u)]_+\,\dd u .
 \label{eq:cost}
\end{equation}
Here \([x]_+=\max\{x,0\}\). This is the negative part of the \emph{mean} at each time, not the expectation of a negative spectral part of a stress operator.

\begin{theorem}
The class of trajectories satisfying the demand is nonempty if and only if
\begin{equation}
 \cosh(\kappa L/4)<e^{2R}.
 \label{eq:feasibility}
\end{equation}
In the feasible regime,
\begin{equation}
 \inf_p E_R^-[p]=\frac{\hbar\kappa}{12\pi}e^{-2R}\sinh(\kappa L/4).
 \label{eq:infimum}
\end{equation}
The infimum is not attained in the smooth class. The same feasibility condition and infimum hold if the initial and final rest positions must coincide, or if the outgoing derivative-field Weyl state on the open interval must agree with the restriction of the chiral thermal state at \(k_BT=\hbar\kappa/(2\pi)\), or if both are required.
\end{theorem}

\section{Flux, feasibility, and the lower bound}

Dirichlet reflection sends the incoming chiral field to \(-\phi_{\mathrm{in}}(p(u))\). The outgoing derivative \(j(u)=\partial_u\phi_{\mathrm{out}}(u)\) therefore has vacuum-induced two-point function
\begin{equation}
 W_p(u,u')=-\frac{\hbar}{4\pi}
 \frac{p'(u)p'(u')}{[p(u)-p(u')-i0]^2}.
 \label{eq:cov}
\end{equation}
The two reflection minus signs cancel in \eqref{eq:cov}. Point splitting and subtraction of the static reference \(W_0=-\hbar/[4\pi(u-u'-i0)^2]\) give the standard Schwarzian flux, cf.~\cite{bianchi}:
\begin{equation}
 F_R=-\frac{\hbar}{24\pi}\{p,u\},\qquad
 \{p,u\}=\frac{p'''}{p'}-\frac32\left(\frac{p''}{p'}\right)^2.
 \label{eq:flux}
\end{equation}
In this normalization the finite term of the derivative ratio in \eqref{eq:cov} after the vacuum pole is \(\{p,u\}/6\). For \(y=(p')^{-1/2}=e^{-\eta}\), \(a=\kappa/2\), \(\ell=e^{-R}\), and \(U=e^R\), \eqref{eq:flux} becomes
\begin{equation}
 F_R=\frac{\hbar}{12\pi}\frac{y''}{y},\quad
 \ell\le y\le U,\quad
 y''\ge a^2y\ \text{on }I .
 \label{eq:y}
\end{equation}
The rest regions give \(y=1,\ y'=0\) there. In particular,
\begin{equation}
 \int_{\R}yF_R\,\dd u=\frac{\hbar}{12\pi}[y']_{-\infty}^{+\infty}=0 .
 \label{eq:weighted}
\end{equation}
This is the weighted sign identity of Bianchi and Smerlak~\cite{bianchi} in the present variables. Our objective \eqref{eq:cost} has no such weight.

Write \(d=L/2\). Apply variation of constants to \(y(s)\) and \(y(-s)\) for \(0\le s\le d\). In both equations the forcing \(y''(\pm s)-a^2y(\pm s)\) is nonnegative and the convolution kernel \(\sinh(a(s-r))/a\) is nonnegative for \(0\le r\le s\). Therefore
\begin{equation}
 y(\pm s)\ge y(0)\cosh(as)\pm\frac{y'(0)}{a}\sinh(as),\qquad
 y(s)+y(-s)\ge 2\ell\cosh(as).
 \label{eq:comparison}
\end{equation}
At \(s=d\), the cap implies \(\ell\cosh(ad)\le U\). Equality would force \(y(-d)=y(d)=U\), so both derivatives would vanish at these points of the complete smooth bounded trajectory. But \eqref{eq:y} gives \(y'(d)-y'(-d)\ge a^2\ell L>0\). Thus \eqref{eq:feasibility} is necessary, and equality is not feasible.

With \(F_R^\pm=[\pm F_R]_+\), combine \eqref{eq:weighted} with \eqref{eq:comparison}:
\begin{equation}
 U E_R^-\ \ge\ \int_{\R} yF_R^-\,\dd u
     =\int_{\R} yF_R^+\,\dd u
     \ \ge\ F_\kappa\int_I y\,\dd u
     \ \ge\ \frac{2\ell F_\kappa}{a}\sinh(ad).
 \label{eq:bound}
\end{equation}
Using \(F_\kappa=\hbar a^2/(12\pi)\) gives the lower bound in \eqref{eq:infimum}. For every admissible trajectory the first inequality is strict. In fact \eqref{eq:weighted} and the positive plateau require \(F_R^->0\) on a nonempty open set. If \(y=U\) throughout that open set, then \(y''=0\) there, contrary to \(F_R^- >0\). Hence \((U-y)F_R^-\) is strictly positive somewhere, and by continuity has positive integral.

\section{Smooth trajectories approaching the bound}

Assume \eqref{eq:feasibility}. On the plateau set
\begin{equation}
 y_*(u)=\ell\cosh(au),\qquad
 p_*(u)=p_0+\frac{\tanh(au)}{a\ell^2}.
 \label{eq:plateau}
\end{equation}
Then \(F_R=F_\kappa\). At \(u=d\), set \(b=\ell\cosh(ad)<U\) and \(q=a\ell\sinh(ad)>0\). We construct the right extension and then reflect \(y\) to construct the left one.

First choose a small junction duration \(\epsilon>0\). On \([d,d+\epsilon]\), starting from value \(b\) and slope \(q\), prescribe
\[
 y''(u)=a^2\ell\cosh(au)\,\psi((u-d)/\epsilon),
\]
where \(\psi\) is a smooth switch taking values in \([0,1]\), equal to one for arguments \(\le 1/3\) and zero for arguments \(\ge 2/3\). This joins the plateau with all derivatives and ends in an increasing affine segment, with value \(b+O(\epsilon)\) and slope \(q_\epsilon=q+O(\epsilon)\). There is no negative flux in this junction.

Pick a smooth, nonnegative unit-integral bump \(\rho\) supported in \((0,1)\), and let \(m=\int_0^1 r\rho(r)\,\dd r\). Fix a small clearance \(\delta>0\) with \(\delta<U-1\). Continue coasting at slope \(q_\epsilon\) up to value \(U-\delta-q_\epsilon\epsilon m\), which is above the previous junction for sufficiently small \(\delta,\epsilon\). If that occurs at \(u_b\), set \(y''=-(q_\epsilon/\epsilon)\rho((u-u_b)/\epsilon)\) during the next interval of length \(\epsilon\). The slope decreases monotonically to zero. The displacement is exactly \(q_\epsilon\epsilon m\), since the velocity at scaled time \(r\) is \(q_\epsilon(1-\int_0^r\rho)\). Thus the brake ends at \(U-\delta\) and is smooth at both joins. Throughout the brake,
\[
 U-\delta-q_\epsilon\epsilon m\le y\le U-\delta .
\]
As \(\delta,\epsilon\) tend to zero, its negative energy tends to \(\hbar q/(12\pi U)\): the integrated decrease of the slope is \(q_\epsilon\) and \(y\) converges uniformly on the brake to \(U\).

Finally, after the brake, choose a fixed smooth nonincreasing switch \(\chi\) equal to one for arguments \(\le0\) and zero for arguments \(\ge1\). Starting at a time \(u_*\) in the constant segment, take
\[
 y(u)=1+(U-\delta-1)\chi((u-u_*)/M)
\]
for a large but finite \(M\). The integrated magnitude of its negative curvature is bounded by \((U-\delta-1)\|\chi''\|_{L^1}/M\); since \(y\ge1\), its negative energy tends to zero as \(M\to\infty\). This matches exactly onto rest. All pieces obey the cap \([\ell,U]\). Reflect the extension by \(y(-u)=y(u)\) and recover \(p\) by integrating \(p'=y^{-2}\) with \(p(0)=p_0\). The result is smooth, timelike, and complete: \(p'\) is strictly positive, both null coordinates run over \(\R\), and the ends are exactly affine of unit slope. The laboratory time obeys \(\dd t/\dd u=(1+p')/2>0\). The two brakes supply the only nonvanishing negative cost in the limit, giving \(2\hbar q/(12\pi U)\), the desired infimum.

\paragraph{Same rest position.}
The difference of the far-end intercepts \(p(u)-u\) equals \(D=\int_\R(y^{-2}-1)\,\dd u\), so the net spatial displacement is \(D/2\). If a finite constructed trajectory has \(D\ne0\), append in its inertial future a weak smooth bump \(y=1+\sigma\epsilon_b f((u-u_1)/T_b)\), with \(\sigma=\operatorname{sgn}D\) and fixed nonzero \(f\ge0\) smooth and compactly supported in \((0,1)\). For sufficiently small \(\epsilon_b>0\) it stays within the cap. Let
\[
 J_{\epsilon_b}=\int_0^1[(1+\sigma\epsilon_b f(r))^{-2}-1]\,\dd r .
\]
It is of opposite sign to \(D\) and of magnitude of order \(\epsilon_b\). Choosing \(T_b=|D|/|J_{\epsilon_b}|\) cancels the displacement exactly, at extra negative cost bounded by \(C\epsilon_b/T_b\). For each fixed \(D\ne0\) this cost can be arbitrarily small. If \(D=0\) no bump is needed. An additive choice of \(p_0\) sets the common rest position if prescribed. This operation does not affect the plateau.

\section{Thermal equality on the outgoing derivative algebra}

For \(u,u'\) in the open plateau, the affine hyperbolic tangent in \eqref{eq:plateau} satisfies
\[
 \frac{p_*'(u)p_*'(u')}{[p_*(u)-p_*(u')]^2}
     =\frac{a^2}{\sinh^2(a(u-u'))}.
\]
On compact subintervals the analytic \(p_*\) maps a sufficiently small negative imaginary shift of \(u\) to the lower half-plane because \(p_*'(u)>0\). Taking the distributional boundary value yields the same Wightman orientation at the coincident pole. Thus on the interval \eqref{eq:cov} is exactly
\begin{equation}
 W_\kappa(u-u')=-\frac{\hbar}{4\pi}
       \frac{a^2}{\sinh^2[a(u-u'-i0)]}.
 \label{eq:kms}
\end{equation}
This is the chiral thermal derivative correlator at \(k_BT=\hbar a/\pi=\hbar\kappa/(2\pi)\); its analytic strip has imaginary-time width \(\pi/a\), with opposite operator order on the other boundary. The reflected state is centered and quasifree, so equality of these smeared Wightman functions gives equality on the Weyl algebra generated by \(j(f)\) for real smooth \(f\) supported inside the plateau. This is a restriction of the translation KMS state on the line, not a KMS claim about dynamics intrinsic to a finite interval. It does not concern the zero mode of the undifferentiated massless field.

Conversely, exact equality of the derivative Weyl states implies equality of the smeared covariances and hence the same vacuum-subtracted stress in the open interval. The smooth flux extends the demand to the endpoints. Thus adding the local thermal condition cannot reduce the lower bound, and the constructions in the previous section meet it exactly. As a normalization check, the finite part of \(a^2/\sinh^2(a\Delta u)\) relative to the vacuum pole is \(-a^2/3\), giving \(F_\kappa\) from \eqref{eq:kms}.

\section{Relation to prior work and scope}

Bianchi and Smerlak~\cite{bianchi} derived the Schwarzian-based linearization and weighted sign necessity. Good, Linder and Wilczek~\cite{remnant} describe why the negative contribution to that identity is favored at high weight. The present comparison exploits the cap twice: the least possible positive weighted area is obtained at the lower endpoint of the allowed \(y\)-range at the plateau center, while the least negative cost is approached by braking near the upper endpoint. This yields an exact unweighted infimum including the strict feasibility boundary.

Hyperbolic and M\"obius-related thermal profiles are known~\cite{moebius}. In the arXiv HTML version of Reyes~\cite{reyes}, Eq.~(31) of Sec.~V.2 gives the hyperbolic tangent in the free-fermion correlator setting; Sec.~V.4 and Fig.~3 compare trajectories that follow the thermal path for a finite time and then deviate to return to the static path. Good and Linder~\cite{evanescent}, especially Secs.~V--VI, give finite approximate flux plateaux and their termination in concrete families. Neither the hyperbolic profile nor the finite-time return is the contribution here. The new constraint is the prescribed laboratory rapidity cap together with optimization of the unweighted negative right mean flux for a given plateau duration and floor.

The signed net cancellation between two null horizons of Ref.~\cite{horizons} concerns a different geometry and observable. No left flux or two-sided energy is optimized here. The theorem also does not cover an accelerating boundary with backreaction, finite reflectivity, bounds on setup or return time or acceleration, a finite-shot temperature measurement, or a black-hole space-time.

\section*{AI and data disclosures}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated.

\end{document}